\documentclass[11pt,a4paper]{amsart}
\pdftrailerid{}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,lmodern,microtype}
\usepackage{booktabs,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\definecolor{Ink}{HTML}{1B3143}
\definecolor{Ocean}{HTML}{00686A}
\definecolor{Rust}{HTML}{A0401C}
\usepackage[unicode,colorlinks,linkcolor=blue!60!black,urlcolor=blue!60!black,
  citecolor=green!40!black,bookmarksnumbered=true,
  pdftitle={Repairing a random assignment under a logarithmic row cap},
  pdfauthor={Jack Kenter},
  pdfsubject={The cost of repairing simultaneous failures under a logarithmic row cap},
  pdfkeywords={random assignment, simultaneous failures, matching repair, recourse, spectral radius}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ei}{\mathbb E_{\mathrm{ind}}}
\newcommand{\Pind}{\mathbb P_{\mathrm{ind}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\Tr}{\mathcal T}
\newcommand{\Good}{\mathcal G_n}
\newcommand{\Dmin}{D_{\min}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\makeatletter\@beginparpenalty=10000\makeatother
\title[Random assignment under a logarithmic row cap]{Repairing a random assignment\\ under a logarithmic row cap}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\urladdr{https://orcid.org/0009-0006-9524-3903}
\date{January 1, 2027. Version 1. Preprint. Not peer reviewed.}
\begin{document}
\begin{abstract}
Some of the pairs in a cheapest assignment fail and the assignment must
be repaired. The cheapest legal repair may reassign many people whose
own pairs were fine. What must we pay to spare more of them? We answer
this for an $n$ by $n$ matrix of independent rate-one exponential costs,
one row for each person, when $k$ uniformly chosen optimal pairs are
forbidden at once, for every deterministic $1\le k=o(n)$. Cap the total number of changed rows,
failures included, at asymptotically $ck\log(en/k)$ with $c>0$ fixed.
The least extra cost above the cheapest legal repair, divided by
$(k/n)\log(en/k)$, converges in probability to a constant $\Phi(c)$. The
extra cost above the original optimum has the same limit. The constant
comes from the spectral radii of positive operators that count
routes made of free and paid steps. A formula known for longer
routes no longer applies: extrapolated to $c=1/4$ it gives $1.50$, while
a computer-assisted bound places $\Phi(1/4)$ between $4.859$ and $4.861$.
The lower bound counts all cheap permutations, with cycles of every
length. For the upper bound we grow a separate search from each failure
and join one route from each into a single legal permutation. The free
steps form a random tree, so the rows are dependent. An exact formula for
the joint probability of everything a stopped search has seen bounds the
effect of this dependence.
\end{abstract}
\maketitle

\section{What does it cost to move fewer people?}

\subsection{A repair with a limit on changes}
Six people, $A$ to $F$, each hold one job. Everyone costs \$10 in their
own job, so the bill is \$60, and every other arrangement costs more.
Then two pairs become impossible: $A$ can no longer do $A$'s job and $E$
can no longer do $E$'s. Every person still needs a job and every job a
person. An arrow in Figure~\ref{fig:example} points to the person whose
job is taken, and its label is the resulting increase in the bill. A move
that is not drawn in any panel costs \$30, an increase of \$20.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 p/.style={draw=Ink,circle,inner sep=0pt,minimum size=6.6mm},
 moved/.style={p,fill=Ocean!14},
 lost/.style={draw=Rust,very thick,densely dashed},
 mv/.style={->,thick,Ocean},
 c/.style={font=\footnotesize,inner sep=1.5pt}]
\foreach \dx in {0,5.6,11.2}{
 \node[p,lost] at (\dx,1.7) {$A$}; \node[p] at (\dx+1.7,1.7) {$B$};
 \node[p] at (\dx+1.7,0) {$C$}; \node[p] at (\dx,0) {$D$};
 \node[p,lost] at (\dx+3.2,1.7) {$E$}; \node[p] at (\dx+3.2,0) {$F$};}
\begin{scope}[shift={(5.6,0)}]
\node[moved,lost] (A) at (0,1.7) {$A$}; \node[moved] (B) at (1.7,1.7) {$B$};
\node[moved] (C) at (1.7,0) {$C$}; \node[moved] (D) at (0,0) {$D$};
\node[moved,lost] (E) at (3.2,1.7) {$E$}; \node[moved] (F) at (3.2,0) {$F$};
\draw[mv] (A)--node[c,above]{$+1$}(B); \draw[mv] (B)--node[c,left]{$+1$}(C);
\draw[mv] (C)--node[c,below]{$+1$}(D); \draw[mv] (D)--node[c,left]{$+1$}(A);
\draw[mv] (E) to[bend left=28] node[c,right]{$+2$}(F);
\draw[mv] (F) to[bend left=28] node[c,left]{$+2$}(E);
\end{scope}
\begin{scope}[shift={(11.2,0)}]
\node[moved,lost] (A) at (0,1.7) {$A$}; \node[moved] (B) at (1.7,1.7) {$B$};
\node[moved,lost] (E) at (3.2,1.7) {$E$}; \node[moved] (F) at (3.2,0) {$F$};
\draw[mv] (A) to[bend left=28] node[c,above]{$+1$}(B);
\draw[mv] (B) to[bend left=28] node[c,below]{$+7$}(A);
\draw[mv] (E) to[bend left=28] node[c,right]{$+2$}(F);
\draw[mv] (F) to[bend left=28] node[c,left]{$+2$}(E);
\end{scope}
\foreach \x/\a/\b in {1.6/(a) Original optimum/bill \$60,
  7.2/(b) Cheapest legal repair/{bill \$68, six move},
  12.8/(c) At most four may move/{bill \$72, four move}}
 {\node at (\x,-.85) {\a}; \node at (\x,-1.3) {\b};}
\draw[->,Ink] (1.6,-1.6)--(1.6,-1.95)--node[below]{\$8: price of the failures}(6.9,-1.95)--(6.9,-1.6);
\draw[->,Ink] (7.5,-1.6)--(7.5,-1.95)--node[below]{\$4: premium for sparing $C$ and $D$}(12.8,-1.95)--(12.8,-1.6);
\end{tikzpicture}
\caption{Three bills. The dashed circles mark the two people whose
original pairs fail; shaded people change jobs. In (b) six people move.
In (c) the swap of $A$ and $B$ replaces the rotation of $A,B,C,D$: it
adds \$8 instead of \$4 and leaves $C$ and $D$ where they were.}
\label{fig:example}
\end{figure}

The three bills play different roles. The original optimum costs \$60.
The cheapest legal repair costs \$68. We must pay this extra \$8 in any
case; it is the price of the failures. If at most four people may change
jobs, the cheapest legal repair costs \$72. The further \$4 is the
\emph{premium} for sparing $C$ and $D$. If at most two may change, only
the direct swap of $A$ and $E$ is left, the bill is \$100 and the premium
is \$32. This paper is about the premium.

The limit counts everyone who changes jobs, including $A$ and $E$, who
have no choice. It applies to the plan as a whole. In (b) one route of
reassignments moves four people and the other moves two. A limit of six
changes, three per failure on average, allows this plan, but a limit of
three on each route would not. A repair may save changes on one failure
and use them on another.

\subsection{The random problem and the answer}
Let $X$ be an $n$ by $n$ array of independent exponential costs of mean
one, $n\ge2$. Rows are people and columns are jobs. A permutation $\pi$
of $[n]=\{1,\dots,n\}$ costs $C(\pi)=\sum_iX_{i,\pi(i)}$, and $\sigma$ is
the almost surely unique cheapest one. Given $X$, choose a set $F$ of $k$
rows uniformly and forbid the $k$ pairs $(i,\sigma(i))$, $i\in F$, all at
once. A permutation is \emph{legal} if it avoids them. Compared with the
original optimum it has extra cost and number of changed rows
\[
 D(\pi)=C(\pi)-C(\sigma),\qquad R(\pi)=\#\{i:\pi(i)\ne\sigma(i)\}.
\]
Let $D_0$ be the least extra cost of a legal permutation, with no limit
on changes. If we allow $L$ changes per failure on average, the least
extra cost and the premium are
\[
 \Dmin(L)=\min\{D(\pi):\pi\text{ legal},\ R(\pi)\le\lfloor kL\rfloor\},
 \qquad \Delta(L)=\Dmin(L)-D_0 .
\]
The minimum of an empty set is infinite. In the example $k=2$, $D_0=8$,
$\Dmin(2)=12$, $\Delta(2)=4$ and $\Delta(1)=32$. Write
\[
 p=\frac kn,\qquad H=\log\frac ep=1+\log\frac nk ,
\]
with natural logarithms. We study caps with $L$ of order $H$.

\begin{theorem}\label{thm:main}
Let $1\le k=k(n)=o(n)$ and $L=L(n)$ be deterministic,
with $L/H\to c\in(0,\infty)$.
As $n\to\infty$,
\begin{equation}\label{eq:main}
 \frac{\Delta(L)}{pH}\ \xrightarrow{\ \Pp\ }\
 \Phi(c)=\sup_{\lambda>0}\frac{1-c\log\rho_\lambda}{\lambda},
\end{equation}
where $\rho_\lambda$ is the spectral radius of the operator $K_\lambda$
in \eqref{eq:kernel}. The ratio $\Dmin(L)/(pH)$ has the same limit. For
each such $k(n)$ both convergences are uniform on compact ranges of
$L/H$: whenever $0<c_1<c_2<\infty$,
$\sup_{c_1\le L/H\le c_2}|\Delta(L)/(pH)-\Phi(L/H)|\to0$ in probability,
and likewise for $\Dmin$.
\end{theorem}

The probability is over the matrix and the failed rows. A single failure
is allowed. The two limits agree because $D_0=o(pH)$ with high
probability: on this scale the price of the failures is negligible
compared with the premium. The function $\Phi$ is positive, finite,
convex and nonincreasing. The theorem gives no rate of convergence and
no bound for a given matrix.

\subsection{Where the formula for longer routes stops}\label{sec:stops}
When $k\to\infty$ the cheapest legal repair changes about $\sqrt{nk}$
rows, up to constant factors \cite[Theorem~1.1]{R}. That is
$p^{-1/2}$ per failure, much more than $H$. For caps in between,
$H\ll L\ll p^{-1/2}$, the companion paper \cite[Theorem~1.2]{R} proves
\[
 \Delta(L)\sim\frac{3p}{2L}\log^2\frac{p^{-1/2}}{L}
 \qquad\text{in probability.}
\]
Put $L=cH$ in this formula. Its coefficient in units of $pH$ tends to
$3/(8c)$, which is $1.50$ at $c=1/4$. But the theorem requires
$L/H\to\infty$, so $1.50$ is an extrapolation to a cap where the theorem
says nothing. It is too small by more than a factor of three.
Theorem~\ref{thm:main} gives the coefficient $\Phi(1/4)$, and the bound
\eqref{eq:range} below yields, by hand,
\[
 \Phi(1/4)\ \ge\ 20-5\log21\ >\ 4.77 .
\]
Appendix~\ref{app:certificate} contains a separate computer-assisted
proof that
\[
 4.859<\Phi(1/4)<4.861 .
\]
The extrapolation and the bounds use the same units, $p\log(e/p)$.
None gives a price for a particular finite matrix.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=3cm,y=.86cm,font=\small,>=Stealth,
  declare function={
   cc(\s)=1/(ln(1+exp(-\s))+1/(1+exp(\s)));
   lo(\s)=ln(cc(\s))-\s-ln(1+exp(\s));}]
\foreach \v/\l in {.1/0.1,.3/0.3,1/1,3/3,10/10}{
 \draw[Ink!18] ({ln(.2)},{ln(\v)})--({ln(4)},{ln(\v)});
 \node[left] at ({ln(.2)},{ln(\v)}) {\l};}
\foreach \v/\l in {.25/{$1/4$},.5/{$1/2$},1/{$1$},2/{$2$},4/{$4$}}{
 \draw[Ink!18] ({ln(\v)},{ln(.055)})--({ln(\v)},{ln(14)});
 \node[below] at ({ln(\v)},{ln(.055)}) {\l};}
\fill[Ocean!24] plot[domain=-4:1.985,samples=70] ({ln(cc(\x))},{lo(\x)})
 -- plot[domain=1.985:-.2835,samples=40] ({ln(cc(\x))},{lo(\x)+ln(2)})
 -- plot[domain=.7065:.2,samples=40] ({ln(\x)},{ln(\x)+1/\x-1}) -- cycle;
\draw[Ocean,thick] plot[domain=-4:1.985,samples=70] ({ln(cc(\x))},{lo(\x)});
\draw[Ocean,thick] plot[domain=1.985:-.2835,samples=40] ({ln(cc(\x))},{lo(\x)+ln(2)})
 -- plot[domain=.7065:.2,samples=40] ({ln(\x)},{ln(\x)+1/\x-1});
\draw[Rust,very thick,densely dashed] ({ln(.2)},{ln(1.875)})--({ln(4)},{ln(.09375)});
\fill[Ink] ({ln(.25)},{ln(4.86)}) circle[radius=1.9pt];
\draw[Rust,thick,fill=white] ({ln(.25)},{ln(1.5)}) circle[radius=2.1pt];
\node[right,align=left] at ({ln(.42)},{ln(8.2)}) {$4.859<\Phi(1/4)<4.861$\\(computer-assisted)};
\draw[->,Ink] ({ln(.415)},{ln(8.2)})--({ln(.262)},{ln(5.05)});
\node[Rust,below,align=center] at ({ln(.335)},{ln(.72)}) {$3/(8c)$ extrapolated\\gives $1.50$};
\draw[->,Rust] ({ln(.30)},{ln(.74)})--({ln(.254)},{ln(1.34)});
\node[right,align=left] at ({ln(1.25)},{ln(1.75)}) {$\Phi(c)$ lies in\\the shaded band};
\draw[->,Ink] ({ln(1.5)},{ln(1.02)})--({ln(1.32)},{ln(.36)});
\node at ({ln(.9)},{ln(.0215)}) {$c$: changes allowed per failure, divided by $\log(e/p)$};
\node[rotate=90] at ({ln(.133)},{ln(.88)}) {premium divided by $p\log(e/p)$};
\end{tikzpicture}
\caption{Both axes are logarithmic. The band between the solid curves is
proved in \S\ref{sec:shape} from closed formulas. The black dot marks the
computer-assisted enclosure at $c=1/4$; no other value of $\Phi$ is
plotted. The dashed line is the formula for longer routes. For every
$c\le0.71$ it lies below the band, so it cannot be the limit there. It gives
the leading behavior of $\Phi$ as $c\to\infty$.}
\label{fig:band}
\end{figure}

The two results meet where they should: $\Phi(c)\sim3/(8c)$ as
$c\to\infty$ (\S\ref{sec:shape}). In the other direction
$\Phi(c)\sim ce^{1/c-1}$ as $c\downarrow0$, so the coefficient grows
exponentially in $1/c$ as the cap tightens. On a long route one can keep walking
until a paid step happens to be cheap, and only long-run averages matter. A
route of about $H/4$ steps has no time to wait. Its cost depends on the
whole distribution of the next price.

\subsection{Why the answer is a rate of growth}\label{sec:idea}
Start with a worker whose match failed. That worker takes a new job,
its holder moves on, and the route ends when someone takes a job left
vacant by a failure. We shall account for costs so that many of
these steps are free and the rest have to be paid for. Measure prices in
units of $1/n$. How many routes of $m$ steps can we afford?

Give a route of price $P$ the weight $e^{-\lambda P}$. The operator
$K_\lambda$ tells us how the total weight of all routes changes with one
more step, and after $m$ steps the total is about $\rho_\lambda^m$. So at
most about $e^{\lambda P}\rho_\lambda^m$ routes cost no more than $P$. To
finish, a route has to hit one of the $k$ failed rows among $n$, a chance
of about $p=e^{1-H}$. With $m=cH$ steps and price $P=bH$ we should
therefore need
\[
 \lambda b+c\log\rho_\lambda\ \ge\ 1\qquad\text{for every }\lambda>0 .
\]
The least such $b$ is $\Phi(c)$. The $k$ routes together then cost
$kbH/n=b\,pH$ in the original units.

Three obstacles separate this heuristic from a proof.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{A repair can have cycles of any length.} Section~\ref{sec:lower}
 counts all cheap permutations together, including those with many very
 short cycles.
\item \emph{A large average number of routes does not give us a route.}
 Section~\ref{sec:build} grows a search from every failure, replaces
 branches that die out, keeps the searches apart and joins one route
 from each into a permutation.
\item \emph{The rows are not independent.} The free steps form a tree, so
 the choice made by one row restricts the others. Section~\ref{sec:build}
 ignores this. Section~\ref{sec:transfer} removes the assumption. The key
 step is the exact formula \eqref{eq:transfer} for the joint
 probability of everything that a stopped search has seen.
\end{itemize}
Section~\ref{sec:charts} sets up the accounting and
Section~\ref{sec:finish} subtracts the price of the failures.
Theorem~\ref{thm:main} uses no computation. It uses no result
of \cite{R}.

\subsection{Relation to earlier work}
The order of the number of changes is not new. Remove the $k$ failed pairs
and forbid their return. While $r$ rows are unmatched, one augmenting path
inserts $O(\log(en/r))$ pairs of cost $O(\log(en/r)/n)$ each. Summing
gives a legal repair with $R=O(kH)$ and $D=O(pH^2)$ with high probability,
even for adversarial failures. See \cite[proof of Lemma~8.1]{K} and, independently,
\cite[proof of Lemma~6]{D}. Shkrob \cite[Lemma~3.2, (21)]{S} gives the
corresponding bounds when no pair is forbidden; such a completion may
restore the failed pairs. These estimates do not price a prescribed ratio
$c=L/H$ on the finer scale $pH$.

There is a related path question: how long a path can one find
at a given average edge cost? See Aldous \cite{path} and Ding
\cite{ding} for independent edge costs. Here the optimal assignment
itself creates free steps, and the available moves depend on ranks
and on the earlier searches.

The rooted coordinates of \S\ref{sec:charts} are those of Mordant
\cite[Lemma~2.1]{M}, who uses uniform costs, in the exponential
setting of Atashbar \cite[\S18]{A}. The ranked prefixes and the column
estimates follow \cite{K}. The tree count uses the R\'enyi--Joyal correspondence
\cite[\S2.2]{H}, and the final matching step uses the radial argument of
\cite[Proposition~18]{A}. We prove what we need from these sources.

\begin{table}[!ht]
\small
\begin{tabular}{@{}ll@{}}
\toprule
$F,\ k,\ p,\ H$ & failed rows, their number, $k/n$ and $\log(e/p)$\\
$D,\ R;\ D_0$ & extra cost and changed rows; least legal extra cost\\
$L,\ \Dmin(L),\ \Delta(L)$ & changes allowed per failure; least extra cost and premium under the cap\\
$K_\lambda,\ \rho_\lambda$ & weighted count of one step, and its spectral radius (\S\ref{sec:onestep})\\
$o,\ \Tr$ & root and tree of free steps; $\Tr(i)$ is the parent of $i$ (\S\ref{sec:law})\\
$W_i,\ U_i,\ \kappa_i$ & scaled own cost, potential and reach of row $i$ (\S\ref{sec:law})\\
$w_j,\ \mu;\ Q,\ \beta_j$ & survival weights and their mean; parent probabilities and $Q(j,1)$ (\S\ref{sec:typical})\\
$\tau_o$ & total weight of the trees with root $o$ and prescribed arrows (Lemma~\ref{lem:arrows})\\
$J,\ g,\ N_*$ & steps, growth factor and head limit of a batch (\S\ref{sec:batch})\\
$d,\ A,\ u$ & exits per failure; mask; number of masks (\S\ref{sec:search})\\
\bottomrule
\end{tabular}
\medskip
\caption{Main notation. ``Scaled'' costs are original costs times $n$.}
\end{table}

\section{Free steps and paid steps}\label{sec:charts}

\subsection{An accounting that makes most steps free}
Return to Figure~\ref{fig:example} and choose a reference person, say $D$.
For each person find the cheapest chain of moves that ends by taking
$D$'s job. Call the extra cost of this chain the \emph{distance} to $D$.
It is 3 for $A$, 2 for $B$, 1 for $C$ and 0 for $D$. Now charge the step
$i\to j$
\[
 (\text{extra cost of the step})+(\text{distance of }j)-(\text{distance of }i).
\]
The charge is never negative, because taking the step and then the best
chain from $j$ is one way to get from $i$ to $D$. It is zero when the
step begins the best chain from $i$. Thus $A\to B$, $B\to C$ and $C\to D$
are free. The step $D\to A$ is charged $1+3-0=4$, and $B\to A$ is charged
$7+3-2=8$.

Around a cycle the distances cancel. The rotation is charged
$0+0+0+4=4$ and the swap $0+8=8$, exactly their extra costs. A free step
need not be cheap: its cost has been moved to another step of the cycle.
The free steps lead everybody to the reference person, so they form a
tree. This is the source both of the long inexpensive routes and of the
dependence between rows.

\subsection{One step of a route in the limit}\label{sec:onestep}
In the random problem choose a reference row, order the rows by distance
to it, nearest first, and describe a row by its position $x\in[0,1]$, the
fraction of rows before it. Here is the limiting rule in the independent
comparison model of \S\ref{sec:typical}, with prices in units of $1/n$.
Section~\ref{sec:transfer} transfers the stopped search to the true
tree; we do not assume independence of its parents.
\begin{enumerate}[leftmargin=2em,itemsep=2pt,label=(\roman*)]
\item \emph{The reach.} The row's own cost decides how far down the
 order its free step can lead. This \emph{reach} $Z$ is uniform on $[x,1]$.
\item \emph{One free step.} It leads to a uniform position in $[0,Z]$.
\item \emph{Paid steps.} The mean number of steps with destination in $dy$
 and basic price in $dt$, $t\ge0$, is $dy\,dt$. The total price is
 $t+\pos{U(Z)-U(y)}$, where $U(x)=\log((1-x)/x)$ and
 $\pos a=\max(a,0)$.
\end{enumerate}
Here $-U(x)$ is the limiting distance of the row at $x$ from the reference
row, measured from the average distance. Figure~\ref{fig:step} shows the
three kinds of step. There is a surcharge only beyond the reach, when $y>Z$. Its reason is
that costs are positive. By leaving its own job a row saves at most its
own cost. If the destination is much farther from the reference row, even
a new job of cost zero does not make up the difference.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=12.4cm,y=1cm,>=Stealth,font=\small]
\draw[Ink,thick] (0,0)--(1,0);
\foreach \x/\l in {0/0,1/1}{\draw (\x,.1)--(\x,-.1) node[below]{$\l$};}
\fill[Ink] (.32,0) circle[radius=2.2pt]; \node[below=2pt] at (.32,0) {$x$};
\draw[Ink,very thick] (.68,.16)--(.68,-.16) node[below]{$Z$};
\draw[->,thick,Ocean] (.32,.07) to[bend right=48] node[above]{free} (.13,.07);
\draw[->,thick,Rust,densely dashed] (.32,.07) to[bend left=46] (.54,.07);
\node[Rust] at (.43,.31) {pay $t$};
\draw[->,thick,Rust,densely dashed] (.32,.07) to[bend left=52] node[above]{pay $t+U(Z)-U(y)$} (.86,.07);
\node[below=2pt] at (.86,0) {$y$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (0,-.62)--node[below=4pt]{within reach: no surcharge}(.675,-.62);
\draw[decorate,decoration={brace,mirror,amplitude=4pt}] (.685,-.62)--node[below=4pt]{beyond reach}(1,-.62);
\end{tikzpicture}
\caption{Steps out of a row at position $x$; 0 is nearest to the
reference row. The free step (solid) stays within the random reach $Z$.
Paid steps (dashed) can go anywhere, with a surcharge beyond the reach.}
\label{fig:step}
\end{figure}

Give each step the weight $e^{-\lambda\,\mathrm{price}}$ and, if it
leads to $y$, the value $f(y)$. The mean total value is
\begin{equation}\label{eq:kernel}
 K_\lambda f(x)=\E\left[\frac1Z\int_0^Zf(y)\,dy+\frac1\lambda\int_0^1
 e^{-\lambda\pos{U(Z)-U(y)}}f(y)\,dy\right],\qquad Z\ \text{uniform on }[x,1],
\end{equation}
since $\int_0^\infty e^{-\lambda t}dt=1/\lambda$. At $x=1$ take $Z=1$,
with no surcharge. For $0<x,y<1$ the operator has the kernel
\[
 K_\lambda(x,y)=\frac{-\log\max(x,y)}{1-x}
 +\frac1{\lambda(1-x)}\int_x^1e^{-\lambda\pos{U(z)-U(y)}}\,dz .
\]
Steps out of one row share the reach $Z$ and are dependent. The operator
records only mean counts. Writing $Z=x+(1-x)V$ with $V$ uniform on
$[0,1]$ shows by bounded convergence that $K_\lambda$ maps continuous
functions on $[0,1]$ to continuous functions. We use the supremum norm.
As $K_\lambda$ is positive, its spectral radius is
$\rho_\lambda=\lim_m\|K_\lambda^m1\|_\infty^{1/m}$, and
$(\min K_\lambda^m1)^{1/m}\le\rho_\lambda\le(\max K_\lambda^m1)^{1/m}$
for every $m\ge1$.

\begin{lemma}\label{lem:power}
For every $\lambda>0$,
\begin{equation}\label{eq:range}
 1+\frac1{2\lambda}\le\min K_\lambda1\le\rho_\lambda
 \le\max K_\lambda1\le1+\frac1\lambda .
\end{equation}
For every $\lambda>0$ and $m\ge1$, with $S_m=\max K_\lambda^m1$,
\[
 S_m/4\ \le\ \min K_\lambda^m1\ \le\ \rho_\lambda^m\ \le\ S_m .
\]
\end{lemma}

The second statement says that the starting position changes the total
weight of all $m$-step routes by at most a factor of four, uniformly in
$m$ and $\lambda$.

\begin{proof}
The free step contributes 1 to $K_\lambda1(x)$. In the paid part the inner
integral is at most 1 and at least $Z$, since destinations $y\le Z$
have no surcharge. As $\E Z=(1+x)/2\ge1/2$, this proves \eqref{eq:range}.

Write $K=K_\lambda$. It preserves the class of nonnegative nondecreasing
functions $f$. Indeed, if $x$ increases then so does $Z=x+(1-x)V$. This
raises the average of $f$ over $[0,Z]$ and lowers every surcharge. Hence
$f=K^{m-1}1$ is nondecreasing and $S_m=Kf(1)=(1+1/\lambda)\int f$. By
\eqref{eq:range} and positivity $Kf=K^{m-1}(K1)\ge(1+1/(2\lambda))f$.
Comparing maxima gives
\[
 \|f\|_\infty\le\frac{1+1/\lambda}{1+1/(2\lambda)}\int_0^1 f\le2\int_0^1 f .
\]
At $x=0$ the reach is uniform on $[0,1]$. Keep only paid steps within
reach, and use $1/Z\ge1$ in the free part:
\[
 Kf(0)\ \ge\ \Bigl(1+\frac1\lambda\Bigr)\int_0^1\!\int_0^zf(y)\,dy\,dz
 \ \ge\ \Bigl(1+\frac1\lambda\Bigr)\int_0^1\pos{2z-1}\,dz\int_0^1f=\frac{S_m}4 .
\]
The second inequality holds because $\int_0^zf\ge\int f-(1-z)\|f\|_\infty
\ge(2z-1)\int f$.
\end{proof}

By \eqref{eq:range} the objective in \eqref{eq:main} is positive for
large $\lambda$, and it is positive only when
$c\log(1+1/(2\lambda))<1$, that is, when
$1/\lambda<2(e^{1/c}-1)$. Since it is at most $1/\lambda$,
\[
 0<\Phi(c)\le2(e^{1/c}-1)<\infty .
\]

\subsection{The exact law for a finite matrix}\label{sec:law}
Relabel the columns so that $\sigma$ is the identity. Column $j$ is now
the job that row $j$ held, and $i\to j$ means that row $i$ takes it.
A step always changes jobs: $i\ne j$. Choose a reference row (the
\emph{root}) uniformly and independently of $X$. Before scaling, give
$i\to j$ weight $X_{ij}-X_{ii}$. Every cycle of such steps has positive
weight since $\sigma$ is the unique optimum, so each row $i$ has
a finite distance to the root, which may be negative. Put
\[
 W_i=nX_{ii},\qquad U_i=-n\,(\text{distance of }i-\text{average distance}).
\]
Number the rows so that $U_1>U_2>\dots>U_n$. From now on a row is
identified with its rank in this order, and $o$ denotes the rank of the
root. Scale costs by $n$. The scaled charge of $i\to j$ is
\[
 nX_{ij}-W_i+U_i-U_j\ \ge\ 0,
\]
and the charges along the changed rows of a permutation $\pi$ add up to
$nD(\pi)$.

\begin{proposition}[Law of the charges]\label{prop:law}
Put $\kappa_i=\#\{j:U_j>U_i-W_i\}$, the reach of row $i$ in ranks. Then
$\kappa_i\ge i$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt,label=\textup{(\alph*)}]
\item Almost surely every row $i\ne o$ has exactly one free step, to its
 \emph{parent} $\Tr(i)\le\kappa_i$, and these steps form a tree $\Tr$ directed to $o$.
\item If $j\ne i$ and $j\ne\Tr(i)$, the charge of $i\to j$ is
 $\xi_{ij}+\pos{U_i-U_j-W_i}$. Given $(U,W,o,\Tr)$ the $\xi_{ij}$ are
 independent exponential variables of mean $n$.
\item The variables $z_r=r(n-r)(U_r-U_{r+1})/n$, $1\le r<n$, are
 independent exponentials of mean one. Given $U$ the $W_i$ are
 independent, with
 \[
  \Pp(\kappa_i\ge j\mid U)=\frac{w_{\max(i,j)}}{w_i},\qquad
  w_j=\exp\Bigl(-\sum_{r<j}\frac{z_r}{n-r}\Bigr).
 \]
\item Given $(U,W)$ the pair $(o,\Tr)$ is uniform over the
 $n^{-1}\prod_i\kappa_i$ rooted trees with $\Tr(i)\le\kappa_i$ for all
 $i\ne o$. Thus, given $U$, the triple $(W,o,\Tr)$ has with respect to the
 product of the law of $W$ and counting measure on rooted trees the density
 \begin{equation}\label{eq:tree}
  \frac n{\kappa_o}\prod_{i\ne o}\frac{\ind_{\{\Tr(i)\le\kappa_i\}}}{\kappa_i} .
 \end{equation}
\item The failed set $F$ is a uniform $k$-subset of ranks, independent of
 all these variables.
\end{enumerate}
\end{proposition}

Appendix~\ref{app:law} gives the proof. The first part of a paid charge is
a fresh exponential price. The second part is the surcharge; it is zero
for $j\le\kappa_i$. Since $w_j\approx1-j/n$, the reach
$\kappa_i/n$ is nearly uniform on $[i/n,1]$, in agreement with
\S\ref{sec:onestep}.

\subsection{Independent rows, typical potentials}\label{sec:typical}
Part (c) says that the \emph{own costs} are independent given $U$. It
does not say that the parents are. We shall often compare with a simpler
model in which they are. In the \emph{independent model}, with law
$\Pind$, draw $W_i$ from its law given $U$ and then a parent uniform
in $\{1,\dots,\kappa_i\}$, independently for all rows, the root
included. Loops and cycles can occur there. We call the pair
$(W_i,\text{parent of }i)$ the \emph{packet} of row $i$. Its two parts are
dependent, since a small own cost means a short reach. We always reveal
them together. Write
\begin{gather*}
 Q(i,j)=\Pind(\text{parent of }i\text{ is }j\mid U)
 =\E\Bigl[\frac{\ind_{\{j\le\kappa_i\}}}{\kappa_i}\Bigm|U\Bigr],\\
 \beta_j=Q(j,1)=\E\Bigl[\frac1{\kappa_j}\Bigm|U\Bigr],\qquad
 \mu=\frac1n\sum_{j=1}^nw_j .
\end{gather*}

\begin{lemma}[Typical potentials]\label{lem:typical}
For every $U$ and all $i,j$ we have $w_j/n\le Q(i,j)\le\beta_j$. There
are an absolute constant $C$ and sets $\Good$ with $\Pp(U\in\Good)\to1$ on
which
\[
 \mu\ge\tfrac13,\qquad \sum_i\beta_i^2\le\frac Cn,\qquad
 \max_in\beta_i\le C\log(en),
\]
and on which the following errors are at most deterministic sequences
tending to zero: $\max_i|w_i-(1-i/n)|$, and, for each fixed $\eta>0$,
$\max|U_i-U(i/n)|$ over $\eta\le i/n\le1-\eta$. Finally
$\E\,n^{-1}\sum_i|U_i|\le2$ and $\E\,n^{-1}\sum_i(n\beta_i)^3\le C$.
\end{lemma}

The proof is in Appendix~\ref{app:law}. We call $U\in\Good$
\emph{typical}. Statements about typical $U$ hold uniformly over $\Good$.

\begin{lemma}[A finite step looks like the limiting step]\label{lem:step}
Let $U$ be typical, let $i=i_n$ satisfy $i/n\to x\in[0,1]$, and let $Z$ be
uniform on $[x,1]$. On a suitable probability space $\kappa_i/n\to Z$
almost surely and, whenever $j_n/n\to y\in(0,1)$, the surcharge
$\pos{U_i-U_{j_n}-W_i}$ converges to $\pos{U(Z)-U(y)}$, read as $0$ if $Z=1$.
\end{lemma}
\begin{proof}
For $0<z<1$, $\Pp(\kappa_i\ge zn\mid U)\to\min\{1,(1-z)/(1-x)\}$, or $1$
if $x=1$. So $\kappa_i/n\to Z$ in law, and we may assume almost sure
convergence. If $0<Z<1$ then $U_{\kappa_i}>U_i-W_i\ge U_{\kappa_i+1}$ by
the definition of the reach, and both ends converge to $U(Z)$. If $Z=1$
then $j_n\le\kappa_i$ for large $n$ and the surcharge is zero.
\end{proof}

\subsection{Trees that contain given arrows}
Both halves of the proof fix some free steps and sum \eqref{eq:tree} over
all trees that contain them. The next lemma bounds the result.

\begin{lemma}\label{lem:arrows}
For each row $i$ let $\widehat Q(i,\cdot)$ be a probability vector on $[n]$
with $\widehat Q(i,j)\ge w_j/n$ for all $j$. Prescribe one arrow
$i\to t_i$ for every $i$ in a set $S$ of rows.
\begin{enumerate}[leftmargin=2em,itemsep=2pt,label=\textup{(\alph*)}]
\item If the arrows contain a directed cycle, where a loop $i\to i$
 counts as a cycle, then no rooted tree contains them.
\item Otherwise let $\tau_o=\sum_{\Tr}\prod_{i\notin S\cup\{o\}}\widehat
 Q(i,\Tr(i))$ for $o\notin S$, summed over the trees with root $o$ that
 contain the arrows. Then $\sum_{o\notin S}\tau_o\le1/\mu$.
\item If $S=\varnothing$ and $\widehat Q=Q$, then $\tau_o\le\beta_o/\mu$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (a) is clear. In (b), following the arrows from any row leads to
exactly one row outside $S$, which we call a \emph{terminal}. Contract each
terminal with all rows that lead to it. In a tree that contains the
arrows, each terminal $i\ne o$ chooses one more arrow, which may land
anywhere in the group of another terminal $j$. So $\tau_o$ is the total
weight of the trees on the terminals directed to $o$, for the weights
\[
 P_{ij}=\sum_{s\text{ in the group of }j}\widehat Q(i,s)\ \ge\ r_j,\qquad
 r_j=\frac1n\sum_{s\text{ in the group of }j}w_s ,\qquad \sum_jr_j=\mu .
\]
By the matrix-tree theorem $\tau_o$ is the determinant of $I-P$ with row
and column $o$ deleted. The matrix $P$ is stochastic and positive, so
only constant vectors are annihilated by $I-P$. The columns of the
adjugate of $I-P$ are such vectors, and its diagonal is $\tau$. Hence it
equals $\ind\tau^{\!\top}$. The matrix $B=P-\ind r^{\!\top}$ is
nonnegative with row sums $1-\mu$, and
\[
 \mu\sum_o\tau_o=r^{\!\top}\ind\tau^{\!\top}\ind
 =\det(I-P+\ind r^{\!\top})=\det(I-B)\le1 .
\]
For the last inequality add one extra vertex and give each terminal an
arrow to it of weight $\mu$. By the matrix-tree theorem $\det(I-B)$ is the
total weight of trees directed to the extra vertex. This is at most the
weight of all maps, a product of row sums equal to 1. For (c), the
adjugate also satisfies $\ind\tau^{\!\top}(I-P)=0$. So $\tau^{\!\top}=\tau^{\!\top}Q$, and
$\tau_o=\sum_i\tau_iQ(i,o)\le\beta_o\sum_i\tau_i\le\beta_o/\mu$.
\end{proof}

\section{No cheaper repair exists}\label{sec:lower}

\begin{proposition}\label{prop:lower}
Let $b<\Phi(c)$. With probability tending to one no legal permutation
has $R\le kL$ and $D\le b\,pH$.
\end{proposition}

The plan is to bound the expected number of such permutations. A
permutation is a collection of cycles whose lengths are limited only by
their sum. We therefore count cycles of all lengths at once. In scaled
costs the budget $D\le b\,pH$ reads $nD\le bkH$.

\step{Step 1: the average weight of one permutation.}
Fix $\lambda>0$, a typical $U$ and a permutation $\pi$ of the ranks, with
moved set $S=\{i:\pi(i)\ne i\}$. We claim that
\begin{equation}\label{eq:one}
 \E\bigl[e^{-\lambda nD(\pi)}\mid U\bigr]\ \le\
 \frac{\max_in\beta_i}\mu\prod_{i\in S}M_{i,\pi(i)},
\end{equation}
where
\[
 M_{ij}=Q(i,j)+\frac{a_{ij}}{n\lambda},\qquad
 a_{ij}=\E\bigl[e^{-\lambda\pos{U_i-U_j-W_i}}\bigm|U\bigr].
\]
The two terms of $M_{ij}$ are a free step and a paid step. To prove
\eqref{eq:one}, split according to the set $S_0\subset S$ of rows for
which $\pi(i)=\Tr(i)$. The other moved rows pay a price and a surcharge.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Average over the prices first. Each of them gives the
 factor $\E e^{-\lambda\xi}=1/(1+n\lambda)\le1/(n\lambda)$.
\item Now forget that $\Tr(i)\ne\pi(i)$ for $i\in S\setminus S_0$. This
 only adds trees.
\item The factor $e^{-\lambda\pos{U_i-U_{\pi(i)}-W_i}}$ depends on $W_i$
 alone. Absorb it into the law of $W_i$. This extracts the constant
 $a_{i,\pi(i)}$ and leaves a new law for $W_i$. The factor increases with
 $W_i$, so $W_i$ and $\kappa_i$ become stochastically larger. The new
 parent probabilities $\widehat Q(i,j)$ need not be larger than $Q(i,j)$,
 but they are at least $\Pp(\kappa_i\ge j\mid U)/n\ge w_j/n$, and the
 new mean of $1/\kappa_i$ is at most $\beta_i$.
\item Integrate \eqref{eq:tree} over all $W_i$. Rows in $S_0$ contribute
 $Q(i,\pi(i))$, the root contributes at most $n\beta_o$ and the other
 rows contribute their parent probabilities. By
 Lemma~\ref{lem:arrows} the sum over the trees and all their roots is at
 most $\max_in\beta_i/\mu$. It is zero if the arrows $i\to\pi(i)$,
 $i\in S_0$, contain a cycle.
\end{enumerate}
Summing the resulting products over $S_0\subset S$ gives \eqref{eq:one}.

\step{Step 2: all permutations together.}
Norms of matrices are maximal row sums. Lemma~\ref{lem:step} and bounded
convergence show that, for every continuous $f$ and with $f_n(j)=f(j/n)$,
\[
 \max_i\bigl|(Mf_n)_i-(K_\lambda f)(i/n)\bigr|\to0
\]
for typical $U$: the free part is the mean of $f_n$ over the first
$\kappa_i$ ranks, and every sequence of rows has a subsequence along which
$i/n$ converges. As $\|M\|\le1+1/\lambda$, we may iterate a fixed number
of times. Take $\rho_\lambda<s<r$ and then a fixed $q$ with
$\|K_\lambda^q1\|_\infty<s^q$. For large $n$ we get $\|M^q\|<s^q$, and
therefore $\|M^\ell\|\le C_ss^\ell$ for \emph{all} $\ell\ge0$. We never
replace a power that grows with $n$ by its limit.

The last step of a cycle returns to its starting row $i$, and
$M_{ji}\le\beta_i+1/(n\lambda)$ for every $j$. Hence
\[
 \operatorname{tr}M^\ell=\sum_{i,j}(M^{\ell-1})_{ij}M_{ji}
 \le C_ss^{\ell-1}\sum_i\Bigl(\beta_i+\frac1{n\lambda}\Bigr)
 \le C_s's^{\ell-1},
\]
because $(\sum\beta_i)^2\le n\sum\beta_i^2\le C$. The bound does not grow
with $n$, even for $\ell=2$. Consider now the sum of the products in
\eqref{eq:one} over all $\pi$ with exactly $m$ moved rows. It is at most
the coefficient of $z^m$ in
\[
 \exp\Bigl(\sum_{\ell\ge2}\operatorname{tr}(M^\ell)\,\frac{z^\ell}\ell\Bigr).
\]
Indeed a cycle of length $\ell$ appears in the trace once for each of its
$\ell$ starting rows, the factorials of the exponential series remove the
order of the cycles, and allowing repeated rows only adds terms. At
$z=1/r$ the exponent is bounded by a constant. Since $r>1$, the sum over
all $\pi$ with at most $\bar m=\lfloor kL\rfloor$ moved rows is at most
$C_rr^{\bar m}$.

\step{Step 3: the failures have to be covered.}
A legal $\pi$ moves every failed row. By Proposition~\ref{prop:law}(e) a
fixed $\pi$ that moves at most $\bar m$ rows contains the random set $F$ in
its moved set with probability at most $(\bar m/n)^k$, independently of
its cost. By Markov's inequality the probability, given a typical $U$, that
some legal $\pi$ has $R\le\bar m$ and $nD\le bkH$ is at most
\[
 \Bigl(\frac{\bar m}n\Bigr)^k e^{\lambda bkH}\,C_rr^{\bar m}\,
 \frac{\max_in\beta_i}\mu .
\]
Divide its logarithm by $kH$. The first factor gives at most
$(\log p+\log L)/H=-1+o(1)$, since $\log p=1-H$ and $\log L=o(H)$. The last one
gives $o(1)$: we have $\log\log n=o(kH)$, as is seen by treating $k\ge\sqrt n$
and $k<\sqrt n$ separately. Altogether we obtain at most
\[
 -1+\lambda b+c\log r+o(1).
\]
As $b<\Phi(c)$, some $\lambda$ satisfies
$\lambda b+c\log\rho_\lambda<1$. Choose $r$ close enough to
$\rho_\lambda$. The exponent is then negative and bounded away from zero.
Since $kH\to\infty$, Proposition~\ref{prop:lower} follows.\qed

\section{Building a repair when rows are independent}\label{sec:build}

Fix $a>\Phi(c)$. We look for a legal permutation with $R\le kL$ and
$nD\le akH$. Throughout this section $U$ is a fixed typical vector and
packets come from the independent model of \S\ref{sec:typical}. The actual
packets are dependent; \S\ref{sec:transfer} deals with this.

Here is the construction in brief. From each failed row grow a search
that multiplies the number of rows reached by a factor $g$ every $J$
steps, until it has reached $d\approx n/(k\sqrt H)$ rows, its
\emph{exits}. A last step connects an exit of each search to a failed
row. The expected total price of all $k$ last steps is $O(k\sqrt H)$,
negligible compared with $kH$. From each search we use one route
and discard the rest.

\subsection{Affordable growth in a bounded number of steps}\label{sec:batch}
First we fix the exchange rate between steps and price. Choose $v$ with
$\Phi(c)/c<v<a/c$. This will be the price allowed per step. By the
definition of $\Phi$,
\[
 \log\rho_\lambda+\lambda v\ \ge\ \frac1c+\lambda\Bigl(v-\frac{\Phi(c)}c\Bigr)
 \qquad(\lambda>0),
\]
and by \eqref{eq:range} the left side tends to infinity as
$\lambda\downarrow0$. So its infimum exceeds $1/c$, and there is
$c'\in(0,c)$ with
\begin{equation}\label{eq:growth}
 \inf_{\lambda>0}\bigl(\log\rho_\lambda+\lambda v\bigr)>\frac1{c'},
 \qquad c'v<a .
\end{equation}
In the heuristic of \S\ref{sec:idea}, this says that the number of
$m$-step routes with price at most $vm$ grows faster than $e^{m/c'}$.

\step{A batch.} Fix $J\ge1$, $\eta\in(0,1/3)$ and $N_*$. A \emph{batch}
from row $i$ is the following experiment. Start one route at $i$ with
price zero and repeat for $J$ generations. Open each row that has been
reached: draw its packet $(W,\text{parent})$ and a Poisson number, of mean
$Jv$, of \emph{offers}. A route that has reached this row branches: one
continuation steps to the parent for free, and each offer gives another
continuation. An offer has a uniform head $j\in[n]$ and a uniform basic
price $t\in[0,Jv]$, and costs $t+\pos{U_{i'}-U_j-W_{i'}}$ from row
$i'$. Drop a route if its head $j$ leaves the interior
$\{\eta\le j/n\le1-\eta\}$ or its accumulated price exceeds $Jv$. The
\emph{output} is the number of routes left after $J$ steps. It is set to
zero if more than $N_*$ heads are drawn, where parents, offers and dropped
heads all count. In the \emph{fresh-copy} batch each opening uses
a new independent packet and new offers, even for a row reached twice.

\begin{lemma}\label{lem:batch}
There are $J\ge1$, an integer $g\ge2$, $\eta\in(0,1/3)$ and $N_*$, which
depend only on $a$, $c$, $v$ and $c'$, such that $J<c'\log g$ and, for
all large $n$, every typical $U$ and every interior starting row, the
fresh-copy batch has mean output at least $3g$.
\end{lemma}
\begin{proof}
\emph{A common start.} The mean number of routes would be easiest to
analyze if every block of steps began in the same way. We arrange this by
counting only some of the routes. By \eqref{eq:kernel} the density at $y$
of the free step from $x$ is
$\E[\ind_{\{Z\ge y\}}/Z]\ge\Pp(Z\ge y)\ge1-y$. On $I=[1/3,1/2]$ it is at
least $1/2$, whatever $x$ is. In a \emph{block} of $m+1$ steps count
only this part $\nu(dy)=\frac12\ind_I(y)\,dy$ of the first step, of total
mass $1/12$, and then $m$ unrestricted steps. This is a way of counting
and not a rule for the search. Put $B=m+1$ and let $M_0(ds)$ be the mean
number of such routes whose total price lies in $ds$. By
Lemma~\ref{lem:power},
\begin{equation}\label{eq:reset}
 G(\lambda):=\int e^{-\lambda s}M_0(ds)=\int K_\lambda^m1\,d\nu
 \ \ge\ \tfrac1{48}\,\rho_\lambda^m .
\end{equation}
By \eqref{eq:growth} we can fix $m$ so large that
$\log G(\lambda)+\lambda Bv>B/c'$ for all $\lambda>0$, with a positive
gap.

\emph{Routes of the right price.} The function
$\log G(\lambda)+\lambda Bv$ tends to infinity as $\lambda\downarrow0$, by
\eqref{eq:range} and \eqref{eq:reset}, and as $\lambda\to\infty$, since
routes with only free steps give $G\ge1/12$. It has a minimizer $t_*$.
Under the probability law $e^{-ts}M_0(ds)/G(t)$ the mean price is
$\bar s(t)=-(\log G)'(t)$, which is strictly decreasing since free and
paid routes both occur. At the minimizer $\bar s(t_*)=Bv$. For $t$ slightly
larger than $t_*$ and $\delta>0$ small we have
\[
 \bar s(t)+\delta<Bv,\qquad \log G(t)+t(\bar s(t)-\delta)>B/c' .
\]
Now join $N$ blocks. Each begins with the same measure $\nu$, so the mean
number of joined routes, sorted by price, is the convolution $M_0^{*N}$.
This is a statement about mean numbers, not about independence of routes.
By Chebyshev's inequality the sum of $N$ independent prices from the
tilted law is within $N\delta$ of $N\bar s(t)$ with probability $1-o(1)$ as
$N\to\infty$. Undoing the tilt, $M_0^{*N}$ gives this window mass at least
\[
 (1-o(1))\exp\bigl\{N[\log G(t)+t(\bar s(t)-\delta)]\bigr\}.
\]
Put $J=NB$. For $N$ large this exceeds $6g$ for some integer
$g>e^{J/c'}$ with $g\ge2$. All these routes cost at most
$N(\bar s(t)+\delta)<Jv$. Fix $N$.

\emph{Cutting off the ends.} Let $\psi$ be a continuous function of the
price, $0\le\psi\le1$, equal to 1 up to $N(\bar s(t)+\delta)$ and equal to 0
from $Jv$ on. Keep only routes that stay in $[\eta,1-\eta]$. As
$\eta\downarrow0$ their mean number weighted by $\psi$ increases to the
unrestricted one, so some $\eta<1/3$ leaves more than $5g$. We obtained this
from every starting position by counting a subset of the routes. It
therefore holds for the count of all routes.

\emph{Finite $n$.} Let $f(y,s)$ be bounded and continuous with $f=0$ for
$s\ge Jv$. In the fresh-copy batch the mean of $f$ after one step from row
$i$ at accumulated price $s$ is
\[
 \E\Bigl[\frac1{\kappa_i}\sum_{j\le\kappa_i}^{\circ}f\bigl(\tfrac jn,s\bigr)
 +\frac1n\sum_j^{\circ}\int_0^{Jv}f\bigl(\tfrac jn,s+t+\pos{U_i-U_j-W_i}\bigr)dt
 \Bigm|U\Bigr],
\]
where the circle restricts to $\eta\le j/n\le1-\eta$. By
Lemma~\ref{lem:step} and bounded convergence it converges to the
corresponding integral when $i/n\to x$ and $s_n\to s$. The limit is
continuous in $(x,s)$, so the convergence is uniform. One step enlarges
earlier errors by at most the factor $1+Jv$. Starting with $\psi$ and
going back $J$ steps, we find a mean above $4g$ for large $n$, uniformly
in the interior starting row. Dropping routes with price above $Jv$ does
not matter, since $\psi$ vanishes there.

\emph{The head limit.} The number $\mathcal N$ of heads drawn is at most
the size of a branching process with $J$ generations and offspring number
$1+\mathrm{Poisson}(Jv)$. So $\E\mathcal N^2\le C$, uniformly in $n$ and
$i$. The output is at most $\mathcal N$. Setting it to zero on
$\{\mathcal N>N_*\}$ costs at most $\E\mathcal N^2/N_*$ in the mean. Take
$N_*$ large enough to keep $3g$.
\end{proof}
All constants, namely $v,c',J,g,\eta$ and $N_*$, are now fixed. They do
not depend on $n$ or $k$.

\subsection{A search from every failure}\label{sec:search}
In the real problem a row has only one packet and cannot be used twice.
The search must therefore keep track of what it has seen. Let $F$ be the
failed set and let $A$ be a set of at most $\lceil n/u\rceil$ rows, where
$u=\lceil H^{1/6}\rceil$. We call $A$ the \emph{mask}. The search
will never open a row in $A\cup F$. Rows in $F$ are the ends of the
routes. The mask is there because the actual root has no parent and we do
not know which row it is. In \S\ref{sec:transfer} the rows are divided
into $u$ masks, one of which contains the root. Here $A$ is any set
fixed in advance; it may meet $F$.

\step{Prices.} On every ordered pair $(i,j)$ put an independent Poisson
process of rate $1/n$ on the price axis, the \emph{clock} of the pair,
independent of the packets. Its first point serves as the exponential
$\xi_{ij}$ of Proposition~\ref{prop:law}(b). On the tree and the diagonal
the clocks are dummies. For $i\ne j$, any point of the clock plus the
surcharge is at least the true charge of $i\to j$, because a tree step has
charge zero. So a bill computed from clocks is never too low.

\step{The rule.} Put
\[
 d=\Bigl\lceil\frac n{k\sqrt H}\Bigr\rceil,\qquad
 r_*=\lceil\log_gd\rceil,\qquad j_r=\min(g^r,d)\quad(0\le r\le r_*).
\]
Keep a list of \emph{blocked} rows. At first it is $A\cup F$. Every row
that is named later, as the target of a launch or as a head in a batch,
whether it is kept or not, joins the list for good. Treat the failed rows
$f$ one after the other.
\begin{enumerate}[leftmargin=2em,itemsep=2pt,label=(\arabic*)]
\item \emph{Launch.} To start a route from $f$, take the unblocked row
 $s$ with $s/n\in I=[1/3,1/2]$ for which the first point of the clock of
 $(f,s)$ is least.
\item \emph{Grow.} The first frontier is one launched row. Given a
 frontier of $j_r$ rows, $r<r_*$, run one batch from each of them in
 turn. If $S$ is their total output, keep the first $\min(S,j_{r+1})$
 endpoints found and make up any shortage by new launches from $f$. These
 $j_{r+1}$ rows form the next frontier.
\item \emph{Reveal and stop.} In a batch, first check the head limit.
 Then open the row: reveal its own cost and its parent together, and
 count the parent as a head. Next reveal the number of offers up to $Jv$
 on its clocks, and then the offers one at a time in random order. As soon as a
 head is already blocked, which includes loops and repetitions, or the
 head limit $N_*$ would be exceeded, stop this batch with output zero.
 Whatever has been revealed remains on record.
\item \emph{Finish.} The last frontier consists of the $d$ \emph{exits}
 of $f$. They are never opened.
\end{enumerate}
We call the event in (3) that a head is already blocked a \emph{collision}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 op/.style={draw=Ink,fill=Ink!82,circle,inner sep=0pt,minimum size=5.4mm,text=white,font=\footnotesize},
 ex/.style={draw=Ink,thick,fill=white,circle,inner sep=0pt,minimum size=5.4mm,font=\footnotesize},
 fr/.style={->,thick,Ocean},
 pd/.style={->,thick,Rust,densely dashed}]
\fill[Ink!12,rounded corners=4pt] (4.75,-.62) rectangle (6.95,.42);
\node[font=\footnotesize] at (6.42,-.1) {mask};
\node[draw=Ink,thick,fill=white,minimum size=5.4mm,inner sep=0pt] (f) at (0,0) {$f$};
\node[op] (s) at (1.75,.95) {$s$};
\node[op] (a) at (3.55,1.75) {$a$}; \node[op] (b) at (3.55,.4) {$b$};
\node[ex] (c) at (5.5,2.25) {$x_1$}; \node[ex] (e) at (5.5,1.25) {$x_2$};
\node[ex] (h) at (5.3,-.1) {$m$};
\node[ex] (g1) at (5.5,-1.15) {$x_3$}; \node[ex] (g2) at (5.5,-1.95) {$x_4$};
\draw[pd] (f)--(s); \draw[fr] (s)--(a); \draw[pd] (s)--(b);
\draw[fr] (a)--(c); \draw[pd] (a)--(e); \draw[fr] (b)--(h);
\draw[pd] (f) to[bend right=8] (g1); \draw[pd] (f) to[bend right=16] (g2);
\node[font=\footnotesize,align=center] at (3.95,-.5) {collision:\\stop};
\node[font=\footnotesize] at (1.75,-1.8) {new launches};
\foreach \x/\l in {1.75/1 row,3.55/2 rows,5.5/4 exits}{\node[font=\footnotesize] at (\x,2.95) {\l};}
\node at (3.3,-2.75) {(a) The search from $f$};
\begin{scope}[shift={(8.35,0)}]
\draw[Ink!55,fill=Ink!5,rounded corners=9pt] (-.42,1.02) rectangle (3.62,2.05);
\node[op] (s) at (0,1.5) {$s$}; \node[op] (a) at (1.6,1.5) {$a$}; \node[ex] (c) at (3.2,1.5) {$x_1$};
\draw[fr] (s)--(a); \draw[fr] (a)--(c);
\draw[Ink!55,fill=Ink!12,rounded corners=9pt] (-.42,-.42) rectangle (2.02,.42);
\node[op] (b) at (0,0) {$b$}; \node[ex] (h) at (1.6,0) {$m$}; \draw[fr] (b)--(h);
\node[ex] at (0,-1.5) {$x_2$}; \node[ex] at (.8,-1.5) {$x_3$}; \node[ex] at (1.6,-1.5) {$x_4$};
\node[draw=Ink,thick,fill=white,minimum size=5.4mm,inner sep=0pt] at (2.4,-1.5) {$f$}; \node at (3.15,-1.5) {$\cdots$};
\node[font=\footnotesize,anchor=west,align=left] at (2.2,0) {rejected parent,\\still recorded};
\node[font=\footnotesize] at (1.6,-.95) {all other rows: unopened};
\node[font=\footnotesize] at (1.6,2.45) {arrows revealed, then contracted};
\node at (1.6,-2.75) {(b) What \S\ref{sec:transfer} has to account for};
\end{scope}
\end{tikzpicture}
\caption{A schematic search with $J=1$, $g=2$, $d=4$. Dark rows were
opened; solid arrows are parents. Dashed arrows use clock prices as
upper bounds: a launch can itself be a free parent step. The parent
$m$ of $b$ lies in the mask, so that batch stops with output zero.
Only two endpoints survive,
and two new launches fill the frontier. The four exits were never opened.
In (b), a tree that agrees with the search must contain all three solid arrows,
including $b\to m$.}
\label{fig:search}
\end{figure}

A frontier row is opened once, in its turn; no exit and no row of $A\cup F$
is ever opened. Since $\sum_{r\le r_*}j_r\le3d$, one search uses at
most $3d$ batches and $3d$ launches. At any time the number of blocked
rows is therefore at most
\[
 |A|+k+3(N_*+1)kd=o(n),\qquad\text{because}\qquad
 \frac{kd}n\le H^{-1/2}+p .
\]
For large $n$ at least $n/7$ rows are always available for a launch. The
rule therefore always finishes with $d$ exits for every $f$. It cannot
fail. The only question is how much it costs.

\step{Yield of a batch.} At the start of a batch condition on the \emph{past}: all
packets, offers and launches seen so far. The past determines
which row is opened next. In the independent model, each unopened
row outside $F$ still has its original packet and outgoing clock
laws, independently of the past. Launches have already revealed
some clock information at failed rows; we treat these separately.

\begin{lemma}\label{lem:yield}
For all large $n$, uniformly in typical $U$, $F$, $A$ and the past, the
output $Y$ of each batch in the independent model satisfies
\begin{equation}\label{eq:yield}
 0\le Y\le N_*,\qquad \Ei[Y\mid\text{past}]\ge2g .
\end{equation}
\end{lemma}
\begin{proof}
Until its first collision the batch can be run together with a fresh-copy
batch from the same row, with the same observations. So by
Lemma~\ref{lem:batch} its mean output is at least $3g$ minus $N_*$ times the probability of a collision. Let $V$ be
the set of blocked rows at some moment. Before a packet is opened, the
probability that its parent lies in $V$ is at most
\[
 \sum_{j\in V}\beta_j\le\Bigl(|V|\sum_j\beta_j^2\Bigr)^{1/2}
 \le\Bigl(\frac{C|V|}n\Bigr)^{1/2} .
\]
We make no such claim once the own cost is known: a row with a very short
reach may be certain to hit $V$. The head of an offer lies in $V$ with
probability $|V|/n$. At most $N_*$ heads are tested and $|V|=o(n)$
uniformly, so the probability of a collision tends to zero.
\end{proof}

\begin{lemma}\label{lem:launch}
In the independent model the expected number of launches per failure is
bounded by a constant. The largest launch price of $f$, summed over
$f\in F$, has expectation $O(k)$. Both bounds are uniform in typical $U$,
$F$ and $A$.
\end{lemma}
\begin{proof}
Consider a frontier of $j=g^r$ rows, $r<r_*$, with total output $S$. Since
$e^{-y/N_*}\le1-(1-e^{-1})y/N_*$ on $[0,N_*]$, \eqref{eq:yield} gives
$\Ei[e^{-Y/N_*}\mid\text{past}]\le e^{-2(1-1/e)g/N_*}$ for each of its $j$
batches. Multiply these bounds and use Markov's inequality:
\[
 \Pind(S<gj\mid\text{past})\le e^{gj/N_*}e^{-2(1-1/e)gj/N_*}=e^{-\theta j},
 \qquad\theta=\frac{(1-2/e)g}{N_*}>0 .
\]
The frontier needs at most $gj$ launches, and none if $S\ge gj$. As
$j$ runs through distinct powers of $g$, the expected number of launches is
at most $1+\sum_{j\ge1}gj\,e^{-\theta j}$. Thus even though
some batch in a long search is likely to fail, the replacements are
few.

Next consider the prices. When $f$ makes a request, let $V'$ be the set of rows then
available. The first points of the clocks from $f$ to $V'$ all exceed the
price of the previous launch from $f$, and their excesses are independent
exponentials of mean $n$. The reason is that available sets only shrink,
and that rows are removed without any knowledge of these excesses. So the
new price exceeds the previous one by an exponential of mean
$n/|V'|\le7$. The last and largest launch price of $f$ is the sum of its
increments. Its expectation is at most seven times the expected number
of launches.
\end{proof}

\subsection{The last step}\label{sec:closing}
Now each search has $d$ exits. The exits are distinct, also between
searches. No exit has been opened, and the clocks from exits to failed
rows have not been looked at. For $f,f'\in F$, including $f=f'$, let
$\Xi_{ff'}$ be the least first point among the clocks from the $d$ exits
of $f$ to $f'$. These $k^2$ minima come from disjoint sets of clocks. So
they are independent exponentials of mean $n/d$. Choose the bijection
$\phi:F\to F$ that minimizes $\sum_f\Xi_{f\phi(f)}$, and let $x_f$ be the
exit of $f$ that attains $\Xi_{f\phi(f)}$.

\begin{lemma}\label{lem:zeta}
The minimum cost of a perfect matching in a $k$ by $k$ array of
independent exponentials of mean one has expectation less than $2$, for
every $k\ge1$. Hence, given all earlier observations,
$\sum_f\Xi_{f\phi(f)}$ has expectation at most $2n/d\le2k\sqrt H$.
\end{lemma}
For the mean-one array the exact expectation is $\sum_{j=1}^k j^{-2}$
by Linusson
and W\"astlund \cite{LW} and independently Nair, Prabhakar and
Sharma \cite{NPS}. Appendix~\ref{app:zeta} gives a scaling proof
of the bound we need. Call the search with
mask $A$ \emph{overpriced} if the largest launch prices and the closing
prices, summed over $f\in F$, exceed $\varepsilon kH$. By the last two
lemmas and Markov's inequality, for every fixed $\varepsilon>0$ and
uniformly in typical $U$, $F$ and $A$,
\begin{equation*}
 \Pind(\text{search with mask }A\text{ is overpriced}\mid U,F)
 \le C_\varepsilon H^{-1/2}.\tag{$\ast$}\label{eq:over}
\end{equation*}

\subsection{One legal permutation that meets both limits}\label{sec:assemble}
For each $f$ keep one route
$f\to s\to\dots\to x_f\to\phi(f)$: one launch, the steps of at most
$r_*$ batches of $J$ steps each, and the closing step. Let $\pi(i)$ be the
next row on the route for every row $i$ on a kept route, and let $\pi(i)=i$ for all
other rows. Every other branch is discarded, so its rows do not move and
its prices are not paid. Figure~\ref{fig:wire} shows an example.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 fl/.style={draw=Ink,very thick,fill=white,minimum size=6mm,inner sep=0pt},
 on/.style={draw=Ink,fill=Ocean!16,circle,inner sep=0pt,minimum size=6mm},
 off/.style={draw=Ink!45,fill=white,circle,inner sep=0pt,minimum size=3mm},
 rt/.style={->,very thick,Ocean},
 gr/.style={->,Ink!45}]
\foreach \y/\n/\t in {0/1/f_1,-2.1/2/f_2}{
 \node[fl] (f\n) at (0,\y) {$\t$};
 \node[on] (s\n) at (2,\y) {}; \node[on] (a\n) at (4,\y) {}; \node[on] (x\n) at (6,\y) {$x_{\n}$};
 \draw[rt] (f\n)--(s\n); \draw[rt] (s\n)--(a\n); \draw[rt] (a\n)--(x\n);
 \node[off] (p\n) at (4,\y+.62) {}; \node[off] (q\n) at (6,\y+.62) {}; \node[off] (r\n) at (6,\y-.6) {};
 \draw[gr] (s\n)--(p\n); \draw[gr] (p\n)--(q\n); \draw[gr] (a\n)--(r\n);}
\draw[rt,densely dashed] (x1) .. controls (9,-.2) and (9,-1.05) .. (6.6,-1.05)
  -- (1.6,-1.05) .. controls (.7,-1.05) and (.5,-1.3) .. (f2);
\draw[rt,densely dashed] (x2) .. controls (8.3,-2.3) and (8.3,-3.2) .. (6.4,-3.2)
  -- (0,-3.2) .. controls (-1.4,-3.2) and (-1.4,-.9) .. (f1);
\node[anchor=west,align=left] at (9.1,-.55) {closing steps (dashed):\\$\phi(f_1)=f_2$, $\phi(f_2)=f_1$};
\node[anchor=west,align=left] at (9.1,-2.2) {gray branches are\\discarded; their\\rows stay in place};
\end{tikzpicture}
\caption{Two searches, one plan. The eight rows on the two kept routes
form one cycle, and each failed row leaves its forbidden pair. If instead
$\phi(f)=f$, the route of $f$ closes into a cycle of its own.}
\label{fig:wire}
\end{figure}

\emph{It is a permutation.} A row can be proposed twice, but the second
proposal hits the blocked list and is rejected. So all rows between the
ends of the kept routes are distinct, and none is in $F$. Each of them
has one predecessor and one successor. Each failed row has one successor,
its launched row, and one predecessor, because $\phi$ is a bijection.

\emph{It is legal.} Each $f$ moves to a launched row, which is not in $F$
and hence is not $f$. This is true also if $\phi(f)=f$.

\emph{It meets the row limit.} A route contains its failed row, one
launched row and at most $J$ more rows for each batch. For large $n$ we have
$\log d\le H$, as $\log d=H-1-\frac12\log H+o(1)$. Since $J<c'\log g$,
\[
 R(\pi)\le k(2+Jr_*)\le k\Bigl(2+J+\frac{J\log d}{\log g}\Bigr)
 \le k(c'H+J+2)\le kL
\]
for large $n$, because $L\sim cH$ and $c'<c$. As $R(\pi)$ is an integer it
is at most $\lfloor kL\rfloor$.

\emph{It meets the price limit.} Each batch adds at most $Jv$ to a route.
Launches and closing steps cost at most their clock prices plus surcharges. As
$W_i\ge0$, all these surcharges together are at most
\[
 \Sigma_F=2\sum_{f\in F}|U_f|+C_\eta k ,
\]
since launched rows and exits lie in the interior, where potentials are
bounded. If the search is not overpriced and $\Sigma_F\le\varepsilon kH$,
then, as charges add up to $nD$,
\[
 nD(\pi)\le kJv\,r_*+2\varepsilon kH\le k\,(c'v+2\varepsilon)H+O(k)
 \le akH
\]
for large $n$, provided $2\varepsilon<a-c'v$. Fix such an $\varepsilon$.

The arguments for legality and the row limit are deterministic: they hold for
every outcome of the rule. The price limit fails only if the search is
overpriced or $\Sigma_F$ is large. The argument never needs $k\to\infty$.
For $k=1$ there is one search, $\phi$ is trivial, $d=\lceil n/\sqrt H\rceil$
with $H=\log(en)$, and the closing clock has mean price
$n/d\le\sqrt H$.

\section{The rows are not independent}\label{sec:transfer}

\subsection{Two rows already show the difficulty}
Take $n=2$ and $w_2=1/2$. Row 1 has reach 1 or 2 with probability $1/2$
each, and row 2 always has reach 2. In the independent model row 1 has
parent 1 with probability $Q(1,1)=3/4$ and row 2 has parent 1 with
probability $Q(2,1)=1/2$. In the true model \eqref{eq:tree} gives the
trees $2\to1$ and $1\to2$ probabilities $3/4$ and $1/4$. The ranked root
is not uniform. Given root 1, row 2 points to 1 with certainty.
\begin{center}\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Mask & Opened row & Parent seen & Probability if independent & True joint probability\\
\midrule
$\{1\}$ & 2 & 1 & $1/2$ & $1/2\times3/2=3/4$\\
$\{1\}$ & 2 & 2 (loop) & $1/2$ & $1/2\times0=0$\\
$\{2\}$ & 1 & 2 & $1/4$ & $1/4\times1=1/4$\\
$\{2\}$ & 1 & 1 (loop) & $3/4$ & $3/4\times0=0$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip\noindent The last column requires the root to lie in the mask
\emph{and} the parent to be as shown. The factor can vanish or exceed one.
Even fixing the root need not restore independence. For $n=3$ with root 3,
each of $1\to2$ and $2\to1$ has positive probability (the other row can
point to 3), but together they form a forbidden cycle.

\subsection{Everything a stopped search has seen}
Fix $U$, $F$, the mask $A$, all clocks and the offer orders.
Given $U$, the failed set, clocks and orders have the same law in both
models, independent of the packets and the root. Now the rule in
\S\ref{sec:search} uses only packets already seen to choose the next
row or stop.

The \emph{transcript} $q$ of the search is the list of \emph{all}
opened rows, in order, each with its packet $(W_i,t_i)$, where $t_i$ is
its parent. This includes the packets opened in batches that were stopped
and the packet whose parent caused the collision. In
Figure~\ref{fig:search} it is the list $s,a,b$ with the parents $a,x_1,m$
and the three own costs. Write $\{q\}$ for the opened rows.

\begin{proposition}\label{prop:transfer}
For typical $U$, the true law of the transcript, restricted to the event
that $o\in A$ and $n\beta_o\le u$, has a density $\Lambda_A(q)$ with
respect to its law in the independent model. If the arrows $i\to t_i$
contain a directed cycle, then $\Lambda_A(q)=0$. Otherwise
\begin{equation}\label{eq:transfer}
 \Lambda_A(q)=\sum_{o\in A,\ n\beta_o\le u}n\beta_o\,\tau_o(q)
 \ \le\ \frac u\mu\ \le\ 3u ,
\end{equation}
where $\tau_o(q)$ is the weight in Lemma~\ref{lem:arrows} for the
prescribed arrows $i\to t_i$, $i\in\{q\}$, and $\widehat Q=Q$.
\end{proposition}

The restriction is part of the statement. The proposition compares a
\emph{joint} probability, of the transcript and the root's position, with an
independent probability. It does not say that packets are independent given
the root, or given that the search succeeds.

\begin{proof}
\emph{What a transcript tells us.} Consider a possible list $q$: distinct
rows outside $A\cup F$, with packet values for which the rule opens
exactly these rows in this order and then stops. The transcript equals $q$
if and only if these rows have these packets. The rule never consulted any
other packet. So in the independent model the law of the transcript at $q$
is the product over $i\in\{q\}$ of
\[
 \Pp(W_i\in dw_i\mid U)\,\frac{\ind_{\{t_i\le\kappa_i\}}}{\kappa_i} .
\]

\emph{The true law.} If $o\in A$ then the root is not opened, and every
opened row has a parent. By \eqref{eq:tree} the joint law of $W$, the
root and the tree is
\[
 \prod_i\Pp(W_i\in dw_i\mid U)\cdot\frac n{\kappa_o}
 \prod_{i\ne o}\frac{\ind_{\{\Tr(i)\le\kappa_i\}}}{\kappa_i} .
\]
For a tree that contains the arrows of $q$, the factors of the rows in $\{q\}$ are
exactly the independent law of $q$. The remaining factors belong to
unopened rows.

\emph{Integrate the unopened rows, and only these.} The root contributes
$\E[n/\kappa_o\mid U]=n\beta_o$. Every other unopened row $i$ contributes
$\E[\ind_{\{\Tr(i)\le\kappa_i\}}/\kappa_i\mid U]=Q(i,\Tr(i))$. Now sum
over all trees that contain the arrows of $q$ and have root $o$. By
definition the sum of the products of the $Q(i,\Tr(i))$ is
$\tau_o(q)$. Summing over the allowed roots gives \eqref{eq:transfer}. If
the arrows contain a cycle there is no such tree and the sum is empty. The
bound is Lemma~\ref{lem:arrows}(b).
\end{proof}

Three points in this proof are easy to miss.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
\item \emph{Integration waits until the search has stopped.} Before that,
 which rows remain unopened depends on what will still be seen. For a
 complete list $q$ the unopened rows are known, and no decision
 has used their packets.
\item \emph{A rejected parent stays in the transcript.} In
 Figure~\ref{fig:search} the arrow $b\to m$ led to a collision and the
 search did not use it. The true tree still has to contain it. If we
 dropped it, the product would no longer be the law of what was revealed.
 The masked row $m$ remains a terminal: it may be the root, or its own
 parent is summed over.
\item \emph{Independence is used elsewhere.} The estimates of
 \S\ref{sec:search} condition on the past within the independent model.
 Here we multiply the probability of the final event by a bounded factor.
 At no stage do we ask what an unopened packet looks like under the true
 law given a partial history.
\end{itemize}

\subsection{The repair exists in the true model}
\begin{proposition}\label{prop:upper}
Let $a>\Phi(c)$. With probability tending to one there is a legal
permutation with $R\le\lfloor kL\rfloor$ and $D\le a\,pH$.
\end{proposition}
\begin{proof}
Divide the ranks in advance into $u=\lceil H^{1/6}\rceil$ masks of size at
most $\lceil n/u\rceil$. Exactly one of them contains the root. If
$o\in A$, then with mask $A$ the rule never asks for the missing parent.
By \S\ref{sec:assemble} it supplies the desired permutation unless the
search with mask $A$ is overpriced or $\Sigma_F>\varepsilon kH$. So
if no such permutation exists, one of the following occurs.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item $U$ is not typical. This has probability $o(1)$.
\item $\Sigma_F>\varepsilon kH$. By Proposition~\ref{prop:law}(e) and
 Lemma~\ref{lem:typical},
 $\E\Sigma_F=2k\,\E n^{-1}\sum_i|U_i|+C_\eta k\le(4+C_\eta)k=o(kH)$.
\item $U$ is typical but $n\beta_o>u$. With no arrows prescribed,
 \eqref{eq:tree} and Lemma~\ref{lem:arrows}(c) give
 $\Pp(o=i\mid U)=n\beta_i\tau_i\le3n\beta_i^2$. Therefore
 \[
  \Pp(n\beta_o>u\mid U)\le\frac3n\sum_{n\beta_i>u}(n\beta_i)^2
  \le\frac3{un}\sum_i(n\beta_i)^3,
 \]
 whose expectation is $O(1/u)$ by Lemma~\ref{lem:typical}.
\item $U$ is typical, and for one of the $u$ masks $A$ we have
 $o\in A$, $n\beta_o\le u$ and an overpriced search. For fixed
 $U,F,A$, clocks \emph{and offer orders}, the transcript determines
 whether the search is overpriced. Apply \eqref{eq:transfer} with
 these variables fixed, then average over clocks and orders and
 use \eqref{eq:over}. For each mask the probability is at most
 $3u\cdot C_\varepsilon H^{-1/2}$. The sum over all masks is at most
 $3C_\varepsilon u^2H^{-1/2}=O(H^{-1/6})$.
\end{enumerate}
Each bound tends to zero, however slowly $H\to\infty$, and $k=1$ is
included.
\end{proof}

\section{From extra cost to premium, and the shape of the curve}\label{sec:finish}

\subsection{Proof of Theorem~\ref{thm:main}}
Propositions~\ref{prop:lower} and \ref{prop:upper} together give
$\Dmin(L)/(pH)\to\Phi(c)$ in probability. This is the cost above the
original optimum. For the premium we subtract $D_0$. Given
$\varepsilon>0$ choose $C$ with $\Phi(C)<\varepsilon$, which is possible
because $\Phi(C)\le2(e^{1/C}-1)$. Removing a limit cannot raise the
minimum, so
\[
 0\le D_0\le\Dmin(CH)\le\varepsilon pH
\]
with probability tending to one. Hence $D_0/(pH)\to0$ in probability and
$\Delta(L)=\Dmin(L)-D_0$ has the same limit. This does not use any
theorem on the cheapest repair.

As a supremum of affine functions of $c$ with slopes
$-\log\rho_\lambda/\lambda<0$, $\Phi$ is convex and nonincreasing. It
is finite, hence continuous. For a fixed sequence $k(n)$ the random
functions $c\mapsto\Dmin(cH)/(pH)$ and $c\mapsto\Delta(cH)/(pH)$ are
nonincreasing and converge at every fixed $c$ to a continuous limit.
Convergence on a finite fine grid and monotonicity between its points give
uniform convergence on compact subsets of $(0,\infty)$.\qed

\subsection{Bounds on the curve}\label{sec:shape}
\emph{The band in Figure~\ref{fig:band}.} Put
$\ell(c)=\sup_{\lambda>0}(1-c\log(1+1/\lambda))/\lambda$. By
\eqref{eq:range}, and by substituting $\lambda/2$ for $\lambda$ in the
upper bound, $\ell(c)\le\Phi(c)\le2\ell(c)$. The curve for $\ell$ is drawn
from its parametric form
\[
 c=\Bigl[\log\Bigl(1+\frac1\lambda\Bigr)+\frac1{1+\lambda}\Bigr]^{-1},
 \qquad \ell(c)=\frac c{\lambda(1+\lambda)} .
\]
A single value of $\lambda$ gives a lower bound. With $c=1/4$ and
$\lambda=1/20$ we get $\Phi(1/4)\ge20-5\log21>4.77$. The extrapolated
coefficient $3/(8c)$ is too small for every $c\le0.71$. To see this, put
$\lambda=c/t$ to write $c\,\ell(c)=\sup_{t>0}t\,(1-c\log(1+t/c))$. As
$c\log(1+t/c)$ increases with $c$, the product $c\,\ell(c)$ decreases with
$c$. At $c=0.71$ the choice $\lambda=0.776$ already gives $\ell(c)>0.531$,
while $3/(8c)<0.529$. We draw no conclusion from this comparison for
$c>0.71$.

\emph{Small $c$.} For independent uniform $Z$ and $Y$ on $(0,1)$ the
variables $U(Z)$ and $U(Y)$ are logistic, and
$\E\pos{U(Z)-U(Y)}=\int G_0(1-G_0)=1$ for the logistic distribution
function $G_0$. If instead $Z$ is uniform on $[x,1]$, the expectation is
smaller. Now $e^{-t}\ge1-t$ gives $K_\lambda1\ge1+\lambda^{-1}(1-\lambda)=1/\lambda$ and
$\rho_\lambda\ge1/\lambda$. Maximizing $(1+c\log\lambda)/\lambda$ gives
\[
 \Phi(c)\le c\,e^{1/c-1},
\]
the other upper curve in Figure~\ref{fig:band}. The choice
$\lambda=e^{1-1/c}$ in $\ell(c)$ gives
$\Phi(c)\ge c\,e^{1/c-1}(1-e^{1-1/c})$ when $c<1$, because
$\log(1+1/\lambda)\le-\log\lambda+\lambda$. Hence
$\Phi(c)\sim c\,e^{1/c-1}$ as $c\downarrow0$.

\emph{Large $c$.} Let $K_\infty f(x)=\E Z^{-1}\int_0^Zf$ be the free part of
\eqref{eq:kernel} and $A_\infty f(x)=\E\int_0^Zf$ the part of the paid
integral within reach. As $-U'\ge4$, the part beyond reach is at most
$\|f\|_\infty\int_0^\infty e^{-4\lambda s}ds=\|f\|_\infty/(4\lambda)$. So
$K_\lambda=K_\infty+\lambda^{-1}A_\infty+O(\lambda^{-2})$ in norm. For
$h(x)=\frac23(x-\frac13)$ we have
\[
 K_\infty h+A_\infty1=\tfrac23\bigl(\tfrac{1+x}4-\tfrac13\bigr)
 +\tfrac{1+x}2=\tfrac23x+\tfrac49=h+\tfrac23 .
\]
Applying $K_\lambda$ to the positive function $1+h/\lambda$ and iterating
upper and lower bounds gives
$\rho_\lambda=1+\frac2{3\lambda}+O(\lambda^{-2})$. The objective is
positive only if $1/\lambda<2(e^{1/c}-1)$, so $t=c/\lambda\le2+o(1)$. On
this range $c$ times the objective is
$t(1-c\log\rho_\lambda)=t-\frac23t^2+O(1/c)$ uniformly. Its maximum tends
to $3/8$, attained near $t=3/4$. Hence $\Phi(c)\sim3/(8c)$ as
$c\to\infty$, which agrees with the formula for longer routes in
\S\ref{sec:stops}.

\subsection{What is not covered}
The two endpoint estimates for $\Phi$ take $n\to\infty$ first.
They give no uniform approximation for a varying ratio $L/H$.
Theorem~1.2 of \cite{R} already gives the premium $\Delta(L)$
when $L/H\to\infty$, however slowly, provided $L\sqrt p\to0$.
Neither that theorem nor Theorem~\ref{thm:main} covers $L/H\to0$
or caps of order $p^{-1/2}$. We do not treat a fixed fee per changed
row or correlated costs. The theorem gives no
rate of convergence. In particular the enclosure of $\Phi(1/4)$ is not a
guarantee for any finite matrix.

\appendix
\section{A computer-assisted bound at one quarter}\label{app:certificate}

This appendix proves $4.859<\Phi(1/4)<4.861$. It concerns only the
operator \eqref{eq:kernel} and is not used in the proof of
Theorem~\ref{thm:main}. In this appendix $F$ denotes the function
\[
 F(t)=\log\rho_t+4(4.861)t-4 ,
\]
not the failed set. The program \texttt{enclose.py}
in the reproduction supplement verifies the following strict bounds by
integer and rational arithmetic.
\[
\begin{array}{c|ccc}
 t&3/61&1/20&4/79\\ \hline
 10^6F(t)&(285,315)&(225,255)&(360,390)
\end{array}
\]

\step{Why three points suffice.} The function $F$ is convex. Indeed
$K_t^m1(x)$ is the Laplace transform at $t$ of the mean number of $m$-step
routes from $x$, sorted by price. Its logarithm is convex in $t$ by
H\"older's inequality. Convexity survives the supremum over $x$, division
by $m$ and the limit $m\to\infty$. Let $t_1<t_2<t_3$ be the three points. Both
outer values exceed the middle one, so $F>0$ outside $[t_1,t_3]$ by convexity.
On $[t_1,t_2]$ the line through the points at $t_2$ and $t_3$, extended to the
left, is a lower bound for $F$. On $[t_2,t_3]$ use the line through the
points at $t_1$ and $t_2$, extended to the right. The smallest values these lines can take, in
millionths, are
\[
 225-165\cdot\tfrac{79}{61}>0\qquad\text{and}\qquad
 225-90\cdot\tfrac{61}{79}>0 .
\]
Thus $F>0$ everywhere, that is, $(1-\frac14\log\rho_t)/t<4.861$ for every
$t>0$. The left side is continuous, negative near zero and tends to zero at
infinity, so its supremum is attained and is also below $4.861$. In the
other direction, replacing $4.861$ by $4.859$ lowers $F(t_2)$ by $400$
millionths and makes it negative. So $(1-\frac14\log\rho_t)/t>4.859$ at
$t=t_2=1/20$.

\step{Bounding the operator between grid points.} For $t=a/b$ the program
uses a positive nondecreasing step function $f$ with integer values $f_j$
on $N=131072$ equal cells. Cells are numbered from zero, closed on the left
and open on the right; the last one contains 1. Floating-point arithmetic
only suggests $f$ and brackets for the numbers $\omega_i=((N-i)/i)^t$. The
program sorts the values $f_j$ and checks that they are positive. At
each interior node it checks that $\omega_i$ lies between $(B_i\pm2)/10^{11}$,
where the integer $B_i$ is stored as \texttt{w[i]}, by raising to the power
$b$ and clearing denominators. It takes $\omega_N=0$.

Let $G(z)$ be the value of $tK_tf$ given that the reach is $Z=z$, before
averaging over $Z$. As in the proof of Lemma~\ref{lem:power}, $G$ is nondecreasing.
At $z=i/N$ with $0<i<N$ and $P_i=\sum_{j<i}f_j$,
\[
 G(i/N)=\frac{tP_i}i+\frac{P_i}N+\frac1{\omega_i}\int_{i/N}^1f(y)
 \Bigl(\frac{1-y}y\Bigr)^t\,dy .
\]
On each cell $f$ is constant and the power is decreasing. Its value
at the right end gives a lower sum and its value at the left end an upper
sum; the opposite bounds are used for the denominator $\omega_i$. At zero the
paid part vanishes by bounded convergence and $G(0+)=tf_0$. At one,
$G(1)=(1+t)P_N/N$. The two integer divisions for the free and the paid part
round down, and adding two to the upper sum covers the loss. The inner
quotient may be rounded first, since $\lfloor(P+\lfloor
x\rfloor)/N\rfloor=\lfloor(P+x)/N\rfloor$ for integers $P$.

For a starting point in cell $j$ compare its reach with a uniform point of
$[j/N,1]$, using the same $V$. The reach is at least as large, by at
most the width of a cell. If the uniform point falls in cell $i$, then
$G(Z)$ lies between the node bounds at $i$ and at $\min(i+2,N)$. Average
these over $i=j,\dots,N-1$ and divide by $f_j$. The least lower ratio and
the greatest upper ratio bound $t\rho_t$: iterate the inequalities and
use $0<\min f\le f\le\max f$ to compare with powers applied to 1.
This works for bounded step functions although \eqref{eq:kernel} was
introduced for continuous functions.

Finally the program compares the two ratios with
$t\exp(4-4(4.861)t+s/10^6)$ for the displayed endpoints $s$. The arguments
of the exponential are rational numbers between zero and four. The
series through degree 24 is a lower bound, and adding twice the next term gives an upper
bound. After the vector and the brackets have been proposed,
all checks use integer or rational arithmetic.

\section{The finite law and typical potentials}\label{app:law}

\subsection{Proof of Proposition~\ref{prop:law}}
\step{The aligned matrix.} By symmetry the column order that puts $\sigma$
on the diagonal is uniform and independent of the aligned matrix. The
latter has the density $n!\,e^{-\sum_{ij}x_{ij}}$ on the set where the
identity is the unique optimum. The root is uniform and independent. Any
two different simple paths with the same ends have different weights
almost surely. So shortest paths to the root are unique, their first
steps form a tree directed to the root, and every other step has a
strictly positive charge.

\step{New coordinates.} Put $\alpha_{ij}=W_i+U_j-U_i$, so that the charge
of $i\to j$ is $nX_{ij}-\alpha_{ij}$. On the tree the charge is zero, and
$nX_{ij}=\alpha_{ij}>0$ says that $\Tr(i)\le\kappa_i$. Off the tree and the
diagonal $nX_{ij}$ exceeds both $0$ and $\alpha_{ij}$. Write
\[
 nX_{ij}=\pos{\alpha_{ij}}+\xi_{ij},\qquad \xi_{ij}>0 .
\]
The charge is then $\xi_{ij}+\pos{-\alpha_{ij}}$, as claimed in (b).
Conversely, take any $W>0$, any $U$, any tree with $\alpha_{i\Tr(i)}>0$ and any
$\xi>0$. In the resulting matrix the charges are zero on the tree and
positive elsewhere off the diagonal. Every cycle contains a step off the
tree, so the identity is the unique optimum, and the tree consists of the
shortest paths. For a given tree fix the root's potential at zero. The tree
entries are then linear in the other $n-1$ potentials, with determinant
$\pm1$ if the rows are ordered by depth, and the other entries are
translations. Centering and sorting the potentials multiply the density
by a constant that is the same for all roots and trees, by symmetry.

\step{The density.} With $\alpha_{ii}=W_i$,
\[
 \sum_{i,j}nX_{ij}=\sum_{i,j}\pos{W_i+U_j-U_i}+\sum\xi_{ij} .
\]
So the $\xi_{ij}$ are independent exponentials of mean $n$, independent of
the rest. This proves (b). Put
$h_i(t)=n^{-1}\sum_j(\pos{t+U_j-U_i}-\pos{U_j-U_i})$. The density of
$(U,W,o,\Tr)$ is proportional to
\[
 \prod_{i\ne o}\ind_{\{\Tr(i)\le\kappa_i\}}\
 \exp\Bigl\{-\frac1n\sum_{i<j}(U_i-U_j)\Bigr\}\prod_ie^{-h_i(W_i)} .
\]
Given $(U,W)$ it does not depend on $(o,\Tr)$. The pair is therefore uniform
over the eligible rooted trees, those with $\Tr(i)\le\kappa_i$ for
$i\ne o$.

\step{The number of eligible trees.} There are $\prod_i\kappa_i$ maps
$\varphi:[n]\to[n]$ with $\varphi(i)\le\kappa_i$. We match them with
eligible rooted trees that have one marked vertex. Write each cycle of
$\varphi$ starting from its smallest label. Order the cycles by decreasing
smallest label and join them into one path. For instance the
cycles $(4\,7)(2\,6\,3)(1)$ become the path $4,7,2,6,3,1$. The first
label is the mark and the last one is the root. All other arrows are kept.
A new arrow leads from the end of a cycle to a smaller label, and it is
eligible because $\kappa_i\ge i$. To invert the map, cut the path before
each new record low and close the pieces; the closing arrows also lead to
smaller or equal labels. Since each rooted tree has $n$ marks, there are
$n^{-1}\prod\kappa_i$ eligible rooted trees. This proves (d).

\step{Integration.} Sum the density over the eligible trees. As
$\kappa_i/n=h_i'(W_i)$ for almost every $W_i$, the density of $(U,W)$ is
proportional to
\[
 \exp\Bigl\{-\frac1n\sum_{i<j}(U_i-U_j)\Bigr\}
 \prod_ih_i'(W_i)e^{-h_i(W_i)} .
\]
Each factor of the product is a probability density. So given $U$ the $W_i$ are
independent with $\Pp(W_i>t\mid U)=e^{-h_i(t)}$. The gap $U_r-U_{r+1}$
occurs $r(n-r)$ times in the sum over $i<j$. This gives the law of the
$z_r$. For $j>i$ we have $\kappa_i\ge j$ if and only if $W_i>U_i-U_j$. The
slope of $h_i$ between $U_i-U_r$ and $U_i-U_{r+1}$ is $r/n$. Therefore
\[
 h_i(U_i-U_j)=\sum_{r=i}^{j-1}\frac rn(U_r-U_{r+1})
 =\sum_{r=i}^{j-1}\frac{z_r}{n-r},
\]
which proves (c). For (e), the failed rows are sampled independently of
the matrix and the root, so they are uniform under any relabeling that
these determine.\qed

\subsection{Proof of Lemma~\ref{lem:typical}}
\emph{Column bounds.} If $i\le j$ then
$Q(i,j)\ge\Pp(\kappa_i\ge j\mid U)/n=w_j/(nw_i)\ge w_j/n$. If $i>j$ then
$Q(i,j)=\beta_i\ge1/n$. For the upper bound let $i\le j$. By (c) the law
of $\kappa_i$ given $\kappa_i\ge j$ is the law of $\kappa_j$, so
$Q(i,j)=\Pp(\kappa_i\ge j\mid U)\beta_j\le\beta_j$. If $i>j$ then
$\kappa_i$ is stochastically larger than $\kappa_j$ and
$Q(i,j)=\beta_i\le\beta_j$.

\emph{Size of the $\beta_j$.} Write
$1/\kappa=1/n+\sum_{v=\kappa}^{n-1}1/(v(v+1))$, take expectations and use
$1-e^{-x}\le x$:
\[
 n\beta_j=1+n\sum_{v=j}^{n-1}\frac{1-w_{v+1}/w_j}{v(v+1)}
 \le1+n\sum_{r=j}^{n-1}\frac{z_r}{n-r}\Bigl(\frac1r-\frac1n\Bigr)
 =1+\sum_{r=j}^{n-1}\frac{z_r}r .
\]
For $j=1,\dots,n-1$ the last sums are the decreasing order statistics of
$n-1$ independent exponentials of mean one; for $j=n$ the sum is zero.
The bounds on $\sum(n\beta_j)^2$ and $\max n\beta_j$ hold with probability
tending to one, by the law of large numbers and a union bound. The bound on
$\E n^{-1}\sum(n\beta_j)^3$ follows as well.

\emph{The weights $w_j$.} The numbers $-\log w_j=\sum_{r<j}z_r/(n-r)$,
$2\le j\le n$, are the increasing order statistics of $n-1$ independent exponentials
of mean one. So $w_2>\dots>w_n$ are those of $n-1$ uniform variables, and
$\max_i|w_i-(1-i/n)|\to0$ in probability. In particular $\mu\to1/2$ in
probability.

\emph{The potentials.} Since $U_r-U_{r+1}=z_r/r+z_r/(n-r)$ and
$\sum U_i=0$,
\[
 U_i=\sum_{r=i}^{n-1}\frac{z_r}r-\sum_{r<i}\frac{z_r}{n-r} .
\]
If $i/n\to x\in(0,1)$ the means of the two sums tend to $\log(1/x)$ and
$\log(1/(1-x))$ and their variances tend to zero. So $U_i\to U(x)$ in
probability. As $U_i$ is monotone in $i$ and $U$ is continuous, the
convergence is uniform on $[\eta,1-\eta]$. Moreover
$\E\sum_i\sum_{r\ge i}z_r/r=n-1$, and the same holds for the other sum. This gives
$\E n^{-1}\sum|U_i|\le2$.

Each of the finitely many convergences, and each fixed $\eta=1/q$, admits
a deterministic error bound that tends to zero and holds with probability
tending to one. Letting $q\to\infty$ slowly with $n$ gives the sets
$\Good$.\qed

\subsection{Proof of Lemma~\ref{lem:zeta}}\label{app:zeta}
Apply the coordinates of Proposition~\ref{prop:law} to a $k$ by $k$ array,
without scaling the costs. Let $x_i$ be the diagonal costs of the aligned
matrix and $y_i$ the potentials, with the root's potential equal to zero.
After the residual prices have been integrated out, the density of $(x,y)$ for a given root
and tree is proportional to
\[
 e^{-\Lambda(x,y)},\qquad \Lambda(x,y)=\sum_{i,j}\pos{x_i+y_j-y_i},
\]
on a cone given by $x_i>0$ and the eligibility of the tree. Write
$(x,y)=\varrho\,(\hat x,\hat y)$, where $\varrho=\sum x_i$ is the minimum
cost and $\sum\hat x_i=1$. There are $2k-1$ coordinates, and
$\Lambda$ is homogeneous of degree one. So given the shape
$(\hat x,\hat y)$ the density of $\varrho$ is proportional to
$\varrho^{2k-2}e^{-\varrho\Lambda(\hat x,\hat y)}$, and its mean is
$(2k-1)/\Lambda(\hat x,\hat y)$. Finally
\[
 \Lambda(\hat x,\hat y)\ge\sum_{i,j}(\hat x_i+\hat y_j-\hat y_i)=k .
\]
Hence the expected minimum cost is at most $(2k-1)/k<2$. For $k=1$ this
is the mean $1$ of a single exponential. In \S\ref{sec:closing} all costs
have mean $n/d$, which gives $2n/d\le2k\sqrt H$.\qed

\section*{Disclosure}
OpenAI models assisted substantially with research, proof development,
adversarial checks, programming and manuscript preparation. Gemini
provided an adversarial review of an earlier draft. Anthropic's Claude
rewrote the exposition for this revision, drew the figures and rechecked
the arguments. The computational certificate concerns only the operator
bound. This manuscript has not been peer-reviewed.

\end{document}